\documentclass[10pt]{amsart}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage{amssymb}
\usepackage{mathrsfs}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\usepackage[color = blue!20, bordercolor = black, textsize = tiny]{todonotes}
\usepackage[capitalise]{cleveref}
\usepackage{comment}

\numberwithin{equation}{section}
\newtheorem{thm}[subsection]{Theorem}
\newtheorem{cor}[subsection]{Corollary}
\newtheorem{lem}[subsection]{Lemma}
\newtheorem{prop}[subsection]{Proposition}

\theoremstyle{definition}
\newtheorem{df}[subsection]{Definition}

\newcommand{\A}{\mathbb{A}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\G}{\mathbb{G}}

\newcommand{\N}{\mathbb{N}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cO}{\mathcal{O}}

\DeclareMathOperator{\Hom}{Hom}

\newcommand{\colim}{\mathop{\mathrm{colim}}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\ul}{\underline}
\newcommand{\ol}{\overline}

\newcommand{\Cone}{\mathrm{Cone}}

\newcommand{\Sm}{\mathrm{Sm}}
\newcommand{\SmlSm}{\mathrm{SmlSm}}

\newcommand{\Adm}{\mathrm{Adm}}

\newcommand{\Sing}{\mathrm{Sing}}

\newcommand{\CSing}{\mathrm{CSing}}

\DeclareMathOperator{\Fun}{Fun}

\DeclareMathOperator{\cofib}{cofib}

\newcommand{\Sh}{\mathrm{Sh}}
\newcommand{\Sp}{\mathrm{Sp}}

\DeclareMathOperator{\map}{map}
\newcommand{\Map}{\operatorname{Map}}

\newcommand{\op}{\mathrm{op}}

\newcommand{\PSh}{\mathrm{PSh}}

\newcommand{\Cube}{\mathrm{Cube}}

\newcommand{\Log}{\mathrm{\ell og}}

\newcommand{\logSH}{\mathrm{logSH}}

\newcommand{\SH}{\mathrm{SH}}

\newcommand{\logH}{\mathrm{logH}}

\newcommand{\MS}{\mathrm{MS}}

\newcommand{\Sta}{\mathrm{Sta}}

\newcommand{\sNis}{\mathrm{sNis}}

\newcommand{\Nis}{\mathrm{Nis}}

\begin{document}
\title{Motivic spectra are logarithmic}

\author{Doosung Park}
\address{Department of Mathematics and Informatics, University of Wuppertal, Germany}
\email{dpark@uni-wuppertal.de}
\date{\today}

\begin{abstract}
For every quasi-compact quasi-separated scheme $S$,
we prove that there exists a symmetric monoidal equivalence
\[\mathrm{MS}(S)\simeq \mathrm{logSH}(S).\]
As an application, we prove that every proper smooth motive is $\mathbb{A}^1$-local if $k$ is a perfect field admitting resolution of singularities.

\end{abstract}
\maketitle

\section{Introduction}

The motivic homotopy category $\SH$ due to Morel--Voevodsky \cite{MV,VoeICM} imposes $\A^1$-invariance.
This condition excludes many interesting cohomology theories, e.g., Hodge cohomology and prismatic cohomology.
There are two different constructions of non $\mathbb{A}^1$-invariant motivic homotopy categories designed to overcome this issue: $\logSH$ due to Binda--Park--{\O}stv{\ae}r \cite{logSH} and $\MS$ (Nisnevich version) due to Annala--Iwasa--Hoyois  \cite{AHI25}.

\medskip

These constructions have their own advantages. The interval $\square:=(\P^1,\infty)$ makes $\logSH$ more computationally friendly, and there is an unstable version $\logH$ that admits a simple geometric model.
Moreover,
having log smooth fs log schemes as representable objects are convenient.
On the other hand, $\MS$ contains less axioms and only written in terms of schemes, so representing cohomology theories are easier.

\medskip

It has been conjectured that $\logSH$ and $\MS$ are equivalent,
see \cite[Construction~4.0.19]{logSH} and \cite[p.~1956]{Hoy_Oberwolfach}.
Such an equivalence would be beneficial to both $\logSH$ and $\MS$ since it would spread advantages of one category to the other category.

\medskip

Recently,
the proof that a natural functor $\omega_\sharp\colon \logSH(S)\to \MS(S)$, sending $X_+$ to $(X-\partial X)_+$,
is fully faithful was appeared in \cite[Corollary~12.6]{Chen}.
Let $\omega^\sharp\colon \MS(S)\to \logSH(S)$ be the left adjoint of $\omega_\sharp$,
which preserves colimits, is symmetric monoidal, and sends $X_+$ to $X_+$.
In this paper, we obtain a full comparison result:

\medskip

\begin{thm}[Theorem \ref{thm:motivic-log-comparison}]
\label{intro.1}
Let $S$ be a qcqs scheme. Then
\[
\omega^\sharp\colon\MS(S)\to\logSH(S)
\]
is a symmetric monoidal equivalence.
\end{thm}

The following is an example of spreading advantages of $\logSH$ to $\MS$.

\begin{cor}\label{cor:sphere-local}
Let $k$ be a perfect field admitting resolution of singularities. Then for every smooth proper scheme $X$ over $k$,
$X_+\in \MS(k)$ is $\mathbb{A}^1$-local.
\end{cor}
\begin{proof}
This is an immediate consequence of \cite[Theorem 1.1]{loghomotopy} and Theorem \ref{intro.1}.
\end{proof}

\subsection*{Notation and convention}

Until Section~\ref{6}, let $S$ be a separated finite-dimensional noetherian scheme.
Let $\Sm_S$ denote the category of qcqs smooth schemes over $S$,
and let $\SmlSm_S$ denote the category of qcqs smooth log smooth fs log schemes over $S$.
For $X\in \Sm_S$,
set $X_+:=\Sigma^\infty X_+\in \MS(S)$,
omitting $\Sigma^\infty$.
A similar convention applies to $X_+\in \logSH(S)$ with $X\in \SmlSm_S$.

\subsection*{Acknowledgement}

This research was conducted in the framework of the DFG-funded research training group GRK 2240: \emph{Algebro-Geometric Methods in Algebra, Arithmetic and Topology}.
We thank Federico Binda for helpful comments on the subject of this paper.

\subsection*{AI disclosure}

It seems that AI assisted Chen's paper \cite{Chen},
which gave us a crucial inspiration toward the proof of Theorem \ref{intro.1}.
With the author's hints, ChatGPT 6.2-Sol proved Theorem \ref{intro.1} as documented in \href{https://hexagonmath.org/pdf/2612.00199v2}{hexagon:2612.00199v2}.
After that,
with further assistance of AI,
the author fully understood the arguments and completely rewrote the manuscript.
AI also helped for revising the manuscript.

\section{Review of the logarithm functor}
\label{sec:logarithm}

In this section, we review the definition of the logarithm functor
\[
\Log\colon\Sh_\Nis(\Sm_S,\Sp)\longrightarrow\Sh_\sNis(\SmlSm_S,\Sp),
\]
which will play a central role in this paper.

Let $\P^1$ denote the fan in $\Z$ with maximal cones $\Cone(e_1)$
and $\Cone(-e_1)$.
Write $\A^1$, $\P^1-0$, and $\G_m$ for its subfans
generated by $\Cone(e_1)$, $\Cone(-e_1)$, and the zero cone, respectively.
For a fan $\Sigma$ and a scheme $X$, let $\Sigma_X$ denote the associated toric scheme over $X$.

Recall from \cite[Definition~1.2]{logSHF2} that for integers $0\leq r\leq n$, an \emph{$r$-standard subdivision} of $(\P^1)^n$ is a smooth subdivision $\Sigma$ of $(\P^1)^n$ satisfying the following conditions:
\begin{enumerate}
\item[\textup{(i)}]
If a ray $\alpha=(\alpha_1,\ldots,\alpha_n)$ of $\Sigma$ has $\alpha_i>0$ for some $1\leq i\leq r$, then $\alpha=e_i$.
\item[\textup{(ii)}]
$\Cone(e_{r+1},\ldots,e_n)\in\Sigma$.
\end{enumerate}
Let $\Sta_{n,r}$ be the category of $r$-standard subdivisions of $(\P^1)^n$, and let $\Sta'_{n,r}$ be the category of subdivisions of $(\P^1)^n$ satisfying \textup{(i)} and \textup{(ii)}.

\begin{prop}
\label{prop:standard-subdivision-cofinality}
For $0\leq r\leq n$, $\Sta_{n,r}$ and $\Sta_{n,r}'$ are cofiltered,
and the inclusion $\Sta_{n,r}\hookrightarrow\Sta'_{n,r}$ is
cofinal.
\end{prop}
\begin{proof}
This is the interpretation of \cite[Propositions~4.7, 4.8]{logSHF1} in terms of fans.
\end{proof}

Consider the category $\Sm_{\F_1}$ in
\cite[Definition B.22]{logSHF1} whose objects are smooth fans and whose
morphisms are morphisms of monoid schemes,
which are more general than morphisms of fans.
Consider also the category $\SmlSm_{\F_1}$ in \cite[Definition~C.15]{logSHF1} obtained by imposing strict normal crossing log structures.
The class $\Adm$ of admissible blow-ups in \cite[Definition~2.4]{logSHF1} admits a calculus of right fractions by \cite[Proposition~2.5]{logSHF1}. Also,
\cite[Proposition~3.10]{logSHF1}
implies that $\square:=(\P^1,\infty)$ is an interval object of $\SmlSm_{\F_1}[\Adm^{-1}]$.

In \cite[Construction~3.11]{logSHF1}, we used the simplicial Suslin functor $\Sing^\square$. Here, we use the cubical Suslin functor $\CSing^\square$ of Appendix~\ref{app:cubical-suslin}.

Until Section~\ref{6}, let $S$ be a finite-dimensional noetherian scheme. We use the logarithm functor of \cite[Definition~5.21]{logSHF1} on presheaves
\[
\Log\colon \PSh(\Sm_S,\Sp)\longrightarrow \PSh(\SmlSm_S,\Sp).
\]

For $F\in\PSh(\Sm_S,\Sp)$, $X\in\Sm_S$, and $r\geq 0$, we use the formula
\begin{equation}
\label{eq:cubical-logarithm}
\Log F(X\times\square^r)\simeq
\colim_{\ul{1}^m\in\Cube^\op}
\colim_{\Sigma\in\Sta_{m+r,r}^\op}F(\Sigma_X).
\end{equation}
We obtain this formula by replacing the simplicial colimit in \cite[(5.9)]{logSHF1} with the cubical colimit, using the argument of \cite[(4.8)]{logSHF1}.

Recall from \cite[Definition~5.26]{logSHF1} that a Nisnevich sheaf $E$ of spectra on $\Sm_S$ is \emph{logarithmic} if the canonical map
\[
E(X)\xrightarrow{\simeq}\Log E(X\times\square^r)
\]
is an equivalence for every $X\in\Sm_S$ and $r\geq 0$.
By \cite[Proposition~5.28]{logSHF1}, this condition
gives $\Log E\in\logSH^{S^1}(S)$.

An object $E\in\MS(S)$ in the sense of \cite{AHI25} is a symmetric $\P^1$-spectrum of Nisnevich sheaves on $\Sm_S$ satisfying elementary blow-up descent. For $X\in\Sm_S$ and $q\in\Z$, set
\[
E^{(q)}(X):=\map_{\MS(S)}\bigl(M_S(X),E(q)\bigr).
\]
We write $E(X)$ for $E^{(0)}(X)$. We also write $X_+$ for $M_S(X)$ and use the notation for pointed schemes to denote their suspension spectra. By \cite[Proposition~5.24]{logSHF1}, the logarithm induces a functor
\[
\Log\colon \MS(S)\longrightarrow
\Sp^\Sigma_{\P^1}\bigl(\Sh_{\sNis}(\SmlSm_S,\Sp)\bigr),
\]
where $\Sp^\Sigma_{\P^1}$ denotes symmetric $\P^1$-stabilization.

We ask whether every $E\in\MS(S)$ is logarithmic, in the sense that the canonical map
\[
E^{(q)}(X)\longrightarrow\Log E^{(q)}(X\times\square^r)
\]
is an equivalence for every $X\in\Sm_S$, $q\in\Z$, and $r\geq 0$. Here \eqref{eq:cubical-logarithm} gives
\begin{equation}
\label{c.1}
\Log E^{(q)}(X\times\square^r)\simeq
\colim_{\ul{1}^m\in\Cube^\op}
\colim_{\Sigma\in\Sta_{m+r,r}^{\op}} E^{(q)}(\Sigma_X).
\end{equation}

\section{0-logarithmicity}

In this section, we give a condition for the map $E(X)\to\Log E(X)$ to be an equivalence. We will employ $n_\pi$ defined below in various places.

\begin{df}
For $n\geq 2$,
let $n_\pi\colon 1\to 1$ be the morphism in $\MS(S)$ obtained by desuspending
\[
s_n\colon \P^1/1\to \P^1/1; \quad z\mapsto z^n.
\]

For a fan $\Sigma$,
we have a morphism of fans $s_n\colon \Sigma\to \Sigma$ given by the lattice multiplication by $n$.
Using \eqref{c.1} and taking colimits,
for $X\in \Sm_S$,
we obtain
\[
s_n^*\colon
\Log E(X)\to\Log E(X),
\]
which is possible since $s_n\colon \square\to \square$ preserves $0$, $1$, and $\infty$.
\end{df}

In algebraic topology,
the $n$th power map of an interval $[0,1]\to [0,1]$ does not change cohomology of a topological space.
This inspires the following result.

\begin{prop}
\label{a.1}
Let $E\in \MS(S)$.
Then for every $X\in \Sm_S$,
\(
s_n^*\colon \Log E(X)\to \Log E(X)
\)
is homotopic to the identity under the canonical map $E(X)\to\Log E(X)$.
\end{prop}
\begin{proof}
Arguing as in \cite[Lemma 4.28]{logSHF1},
it suffices to show that $s_n^*\colon \CSing^\square F \to \CSing^\square F$ is homotopic to the identity for $F\in \PSh(\SmlSm_{\F_1}[\Adm^{-1}],\Sp)$.
Since
\[
\CSing^\square
\colon
\PSh(\SmlSm_{\F_1}[\Adm^{-1}],\Sp)
\to
\PSh(\SmlSm_{\F_1}[\Adm^{-1}],\Sp)[\square^{-1}]
\]
is homotopic to the localization functor $L_\square$ by Proposition \ref{prop:cubical-suslin-localization},
the universal property of $L_I$ implies
\[
\Map_{F/}
(\CSing^\square F,\CSing^\square F)\simeq *.
\]
This implies the desired claim.
\end{proof}

\begin{lem}
\label{lem:cofiber-nilpotence}
Let $A\xrightarrow{i}B\to C$ be a cofiber sequence in a stable $\infty$-category $\cC$, and let $(f,g,h)$ be an endomorphism of the cofiber sequence.
If two of $f,g,h$ are nilpotent, then so is the third.
\end{lem}
\begin{proof}
After rotating the cofiber sequence, we may assume
that $f^a\simeq 0$ and $h^c\simeq 0$ for some $a,c\geq 1$.
Then $g^c\simeq i  u$ for some $u\colon B\to A$, so $g^{a+c}\simeq g^a  i  u\simeq i  f^a  u\simeq 0$.
\end{proof}

\begin{prop}
\label{a.2}
Let $E\in \MS(S)$, and let $n\geq 2$.
Assume one of the following conditions:
\begin{enumerate}
\item[\textup{(i)}]
$n_\pi\colon E\to E$ is nilpotent,
\item[\textup{(ii)}]
$n_\pi^j-\id \colon E\to E$ is invertible for every $j\geq 1$.
\end{enumerate}
Then for every $X\in \Sm_S$,
we have
\[
E(X)
\xrightarrow{\simeq}
\Log E(X).
\]
\end{prop}
\begin{proof}
Let $F$ be its cofiber.
By Proposition~\ref{a.1},
$s_n^*\colon F\to F$ is invertible.
If we know that $s_n^*$ is nilpotent or $s_n^*-\id$ is invertible on $F$, then $F\simeq 0$.
Hence it suffices to show one of these two claims.

We can write $F$ as a colimit of $G(\Sigma):=E(X\times\Sigma)/E(X)$ for smooth complete fans $\Sigma$.
The multiplication by $n$ on the lattice of $\Sigma$ induces $s_n\colon \Sigma\to \Sigma$.
It suffices to show that $s_n^*$ is nilpotent on $G(\Sigma)$ in the case of (i) and $s_n^*-\id$ is invertible on $G(\Sigma)$ in the case of (ii).

We proceed by induction on the dimension $d$ of $\Sigma$.
The claim is clear if $d=0$,
so assume $d>0$.
If $\Sigma'\to \Sigma$ is a star subdivision, then a blow-up square yields a cartesian square
\[
\begin{tikzcd}
G(\Sigma)\ar[d]\ar[r]&
G(\Delta)\ar[d]
\\
G(\Sigma')\ar[r]&
G(\Delta')
\end{tikzcd}
\]
for some $\Delta$ and $\Delta'$ with dimensions $<d$.
In case \textup{(i)} apply Lemma~\ref{lem:cofiber-nilpotence};
in case \textup{(ii)} apply exactness to $s_n^*-\id$.
Hence by induction, the claim holds for $\Sigma$ if and only if it
holds for $\Sigma'$. Toric weak factorization
\cite[Theorem~A]{zbMATH00963264} reduces the claim to
$\Sigma=(\P^1)^d$.

Then $G(\Sigma)$ is a direct sum of copies of
\(
E(X\times (\P^1/1)^j)
\)
for $j\geq 1$,
so it suffices to show that $s_n^*$ is nilpotent on $E(X\times (\P^1/1)^j)$ in the case of (i) and $s_n^*-\id$ is invertible on $E(X\times (\P^1/1)^j)$ in the case of (ii).
Since we obtain $n_\pi^j$ as a desuspension of $s_n\colon (\P^1/1)^j\to (\P^1/1)^j$,
we have
\[
s_n^*=n_\pi^j
\colon
E(X\times (\P^1/1)^j)
\to
E(X\times (\P^1/1)^j),
\]
where $n_\pi^j$ acts covariantly on $E$.
Now, the wanted claims are consequences of the assumptions (i) and (ii).
\end{proof}

\section{\texorpdfstring{$r$}{r}-logarithmicity}

In this section, we compare $\Log E(X\times\square^{r-1})$ with $\Log E(X\times\square^r)$.

The following is an adaptation of \cite[Lemma 12.2]{Chen}.

\begin{lem}
\label{lem:torus-square-nilpotence}
Let $\Sigma$ be a $d$-dimensional smooth complete fan.
For $a\in\Gamma(S,\cO_S^\times)$ and $v:=(v_1,\ldots,v_d)\in\Z^d$, consider the morphism
\[
v(a)\colon \G_m^d\to\G_m^d;
\quad
(z_1,\ldots,z_d)\mapsto(a^{v_1}z_1,\ldots,a^{v_d}z_d),
\]
which extends to an endomorphism of $\Sigma_S$.
Then
\[
1-v(a^2)\colon(\Sigma_S)_+\to(\Sigma_S)_+
\]
is nilpotent.
\end{lem}
\begin{proof}
We proceed by induction on $d$.
The claim is clear if $d=0$, so assume $d>0$.
Let $\langle a\rangle\colon \P^1/\infty\to\P^1/\infty$ be the morphism induced by $\P^1\to\P^1;\ z\mapsto az$.
By \cite[Proposition~5.2]{Hoy},
we have $\langle a^2\rangle=1$.
If $\Sigma=(\P^1)^d$, then the splitting
\[
(\P^1_+)^{\otimes d}\simeq \bigl(1\oplus \P^1/\infty\bigr)^{\otimes d}
\]
identifies $v(a^2)$ with $\bigotimes_{i=1}^{d}\bigl(1\oplus\langle (a^{v_i})^2\rangle\bigr)$.
Thus $1-v(a^2)=0$ in this case.

For general $\Sigma$, if $\Sigma'\to\Sigma$ is a star subdivision, the blow-up square induces a cartesian square
\[
\begin{tikzcd}
(\Delta'_S)_+ \ar[r] \ar[d] & (\Sigma'_S)_+ \ar[d]\\
(\Delta_S)_+ \ar[r] & (\Sigma_S)_+
\end{tikzcd}
\]
with $\dim\Delta,\dim\Delta'<d$.
By induction and Lemma~\ref{lem:cofiber-nilpotence}, nilpotence is equivalent for $\Sigma$ and $\Sigma'$.
Toric weak factorization \cite[Theorem A]{zbMATH00963264} reduces the claim to the case $\Sigma=(\P^1)^d$.
\end{proof}

The following rewrites a part of \cite[Lemma 12.3]{Chen}.

\begin{lem}
\label{lem:torus-shear-refinement}
Let $\Sigma\in\Sta_{m,r}$, where $m\geq r\geq 0$.
Then for every $j\geq 1$, there exists $\Delta\in\Sta_{m+1,r}$ refining $\Sigma\times\P^1$ such that the lattice map
\[
g_j\colon \Z^{m+1}\longrightarrow\Z^m;
\quad
(z_1,\ldots,z_m,t)\longmapsto(z_1+2jt,z_2,\ldots,z_m)
\]
induces a fan morphism $\Delta\times_{\P^1}\A^1\to\Sigma$,
where $\Delta\to\P^1$ is the projection onto the last coordinate.
\end{lem}
\begin{proof}
When $m=0$, take $\Delta=\Sigma\times\P^1$.
For $m\geq 1$, consider
\[
\Sigma_+:=
\{\sigma\cap g_j^{-1}(\tau)\mid \sigma\in\Sigma\times\A^1,\ \tau\in\Sigma\}
\]
and glue it to $\Sigma\times(\P^1-0)$ along $\Sigma\times\G_m$ to obtain $\Sigma'$.
By \textup{(i)} and \textup{(ii)}, the positive orthant $\Cone(e_1,\ldots,e_m)$ belongs to $\Sigma$. Since
\[
g_j\bigl(\Cone(e_1,\ldots,e_{m+1})\bigr)=\Cone(e_1,\ldots,e_m),
\]
the positive orthant is also a cone of $\Sigma'$. Its face $\Cone(e_{r+1},\ldots,e_{m+1})$ gives \textup{(ii)} for $\Sigma'$.

Suppose a ray $\alpha$ of $\Sigma_+$ has $\alpha_i>0$ for some $1\leq i\leq r$, and write $\sigma\cap g_j^{-1}(\tau)$ for a cone containing it. The cone $\sigma$ splits off the ray of $e_i$ by \textup{(i)}, as does $\tau$ since the $i$th coordinate of $g_j(\alpha)$ is at least $\alpha_i$. Thus both $e_i$ and $\alpha-\alpha_i e_i$ belong to $\sigma\cap g_j^{-1}(\tau)$. Since $\alpha$ generates a ray of this cone, $\alpha=e_i$. The cones on the other chart already satisfy \textup{(i)}.
Hence $\Sigma'\in\Sta'_{m+1,r}$.
By Proposition~\ref{prop:standard-subdivision-cofinality}, there exists a subdivision $\Delta\to\Sigma'$ such that $\Delta\in\Sta_{m+1,r}$.
By construction, we have the composite $\Delta\times_{\P^1}\A^1\longrightarrow\Sigma_+\xrightarrow{g_j}\Sigma$.
\end{proof}

The following result is the technical crux of this paper,
which adapts \cite[Proof of Proposition 12.4]{Chen}.

\begin{prop}
\label{prop:logarithm-cubical-invariance}
Let $E\in \MS(S)$.
Then for $X\in\Sm_S$ and $r\geq 1$, the morphism
\[
p^*
\colon \Log E(X\times \square^{r-1})
\to
\Log E(X\times \square^r)
\]
induced by the projection $p\colon \square^r\to \square^{r-1}$ forgetting the first coordinate is an equivalence.
\end{prop}
\begin{proof}
Consider
\[
\delta^*\colon \Log E(X\times\square^r)\to\Log E(X\times\square^{r-1}),
\]
where $\delta\colon \square^{r-1}\to\square^r$ is given by
$(z_1,\ldots,z_{r-1})\mapsto(0,z_1,\ldots,z_{r-1})$.
Since $\delta^*p^*\simeq\id$, it suffices to show
$p^*\delta^*\simeq\id$.

For $U=\G_m,\A^1,\P^1-0,\P^1$, set
\[
F(U)=
\colim_{\ul{1}^m\in\Cube^\op}
\colim_{\Sigma\in\Sta_{m+r+1,r}^{\op}}
E(\Sigma_X\times_{\P^1}U).
\]
The morphism $\Sigma_X\to\P^1$ is induced by the composite of $\Sigma\to(\P^1)^r\times(\P^1)^{m+1}$ with the projection onto the last coordinate.
By Zariski descent, there is an induced cofiber sequence
\begin{equation}
\label{eq:torus-action-cofiber}
F(\P^1)\to F(\A^1)\oplus F(\P^1-0)\to F(\G_m).
\end{equation}
For $\Sigma\in\Sta_{m+r+1,r}$, we have a natural morphism
\[
\Sigma_X\times_{\P^1}\G_m\longrightarrow\Sigma'_X\times\G_m,
\]
where $\Sigma'\in\Sta_{m+r,r}$ is the restriction of $\Sigma$ to the lattice $\Z^{m+r}\times\{0\}$.
Hence
\[
F(\G_m)\simeq\Log E(X\times\square^r\times\G_m).
\]

For $\Sigma\in\Sta_{m+r,r}$ and $j\geq 1$, consider $\Delta$ in Lemma~\ref{lem:torus-shear-refinement}.
The fan morphism induces
\[
E(\Sigma_X)\to E(\Delta_X\times_{\P^1}\A^1).
\]
Taking colimits and using that $\Sta_{m+r+1,r}$ is cofiltered, we obtain a morphism
\[
\beta_j^*\colon\Log E(X\times\square^r)\to F(\A^1).
\]
Write $\rho^*$ for the maps from $\Log E(X\times\square^r)$ to $F(\P^1-0)$ and $F(\G_m)$ induced by projection.
Let $u^*$ be the endomorphism of $F(\G_m)$ induced by multiplication of the first torus coordinate by $t^2$, where $t$ is the coordinate on $\G_m$.
Writing $i_0^*$ and $i_1^*$ for evaluation at $t=0$ and $t=1$, respectively, we have
\begin{equation}
\label{eq:torus-action-specializations}
i_0^*\beta_j^*\simeq p^*\delta^*,
\qquad
\beta_j^*|_{\G_m}\simeq (u^*)^j\rho^*,
\qquad
i_1^*\beta_j^*\simeq\id.
\end{equation}
Indeed, at $t=0$ the two compositions act by
\[
\begin{aligned}
(z_1,\ldots,z_{m+r})
&\overset{i_0}{\longmapsto} (z_1,\ldots,z_{m+r},0)
 \overset{\beta_j}{\longmapsto} (0,z_2,\ldots,z_{m+r}),\\
(z_1,\ldots,z_{m+r})
&\overset{p}{\longmapsto} (z_2,\ldots,z_{m+r})
 \overset{\delta}{\longmapsto} (0,z_2,\ldots,z_{m+r}).
\end{aligned}
\]
Over $\G_m$, the two maps act by
\[
\begin{aligned}
(z_1,\ldots,z_{m+r},t)
&\overset{\beta_j}{\longmapsto} (t^{2j}z_1,z_2,\ldots,z_{m+r}),\\
(z_1,\ldots,z_{m+r},t)
&\overset{u^j}{\longmapsto} (t^{2j}z_1,z_2,\ldots,z_{m+r},t)
 \overset{\rho}{\longmapsto} (t^{2j}z_1,z_2,\ldots,z_{m+r}).
\end{aligned}
\]
At $t=1$ the multiplier $t^{2j}$ is $1$.
We also have $i_1^*\rho^*\simeq\id$.

For $\Sigma\in\Sta_{m+r,r}$, consider the structure morphism $f\colon X\times\G_m\to S$.
We have
\begin{equation}
\label{eq:torus-action-mapping-spectrum}
E(X\times\Sigma\times\G_m)
\simeq
\map_{\MS(X\times\G_m)}
\bigl((X\times\Sigma\times\G_m)_+,f^*E\bigr).
\end{equation}

By \eqref{eq:torus-action-specializations} and Lemma~\ref{lem:torus-square-nilpotence}, $1-u^*$ is nilpotent on the right-hand side of \eqref{eq:torus-action-mapping-spectrum}, hence on $E(X\times\Sigma\times\G_m)$.
It follows that
\[
\colim\bigl(F(\G_m)\xrightarrow{1-u^*}F(\G_m)\xrightarrow{1-u^*}\cdots\bigr)\simeq 0.
\]
Thus $1-u^*$ acts locally nilpotently on $\pi_a F(\G_m)$ for each $a$.

Let $x\in\pi_a\Log E(X\times\square^r)$, and put $\bar{x}:=\rho^*(x)\in\pi_a F(\G_m)$.
Then $(1-u^*)^N\bar{x}=0$ for some $N\geq 1$.
By \eqref{eq:torus-action-specializations} and the binomial formula, the element
\[
\left(\sum_{j=1}^N(-1)^{j+1}\binom Nj\beta_j^*(x),\,\rho^*(x)\right)
\]
of $\pi_a F(\A^1)\oplus\pi_a F(\P^1-0)$ maps to zero under the difference of the restrictions to $\pi_a F(\G_m)$.
Thus \eqref{eq:torus-action-cofiber} gives a class $\tilde{x}\in\pi_a F(\P^1)$ mapping to this element.
By \eqref{eq:torus-action-specializations} and $\sum_{j=1}^N(-1)^{j+1}\binom Nj=1$, we obtain
\[
i_0^*\tilde{x}=p^*\delta^*x,
\qquad
i_1^*\tilde{x}=x.
\]
By Lemma~\ref{lem:cubical-endpoints}, the maps
\[
i_0^*,i_1^*\colon F(\P^1)\simeq\Log E(X\times\square^{r+1})
\rightrightarrows \Log E(X\times\square^r)
\]
are homotopic.
Therefore $p^*\delta^*x=x$ for every homotopy class $x$.
Together with $\delta^*p^*\simeq\id$, this shows that $p^*$ and $\delta^*$ are equivalences.
It follows that $p^*\delta^*\simeq\id$.
\end{proof}

\section{\texorpdfstring{$n_\pi$}{n-pi}-invertibility}

We begin with a toric dualizability.

\begin{prop}
Let $\Sigma$ be a smooth complete fan.
Then $\Sigma_{S+}\in \MS(S)$ is dualizable.
\end{prop}
\begin{proof}
Arguing as in Proof of Lemma \ref{lem:torus-square-nilpotence},
we reduce to showing $(\P_+^1)^d$ is dualizable for every $d$,
which is clear.
\end{proof}

We introduce notation to abbreviate some of the arguments.

\begin{df}
For $r\geq 0$, define the objects
\[
\Log_{[r]}^\vee:=
\colim_{\ul{1}^m\in\Cube^\op}
\colim_{\Sigma\in\Sta_{m+r,r}^{\op}} (\Sigma_{S+})^\vee,
\qquad
\ol{\Log}_{[r]}^\vee:=\cofib\bigl(1\to\Log_{[r]}^\vee\bigr)
\]
of $\MS(S)$,
where $(\Sigma_{S+})^\vee$ denotes the dual of $\Sigma_{S+}$.
The map from $1$ is induced by dualizing the structure maps $M_S(\Sigma_S)\to 1$.
\end{df}

\begin{prop}
\label{prop:logarithm-motive}
Let $E\in\MS(S)$. For $X\in\Sm_S$ and $r\geq 0$, we have
\[
\Log E(X\times\square^r)\simeq
\map_{\MS(S)}\bigl(X_+,E\otimes\Log_{[r]}^\vee\bigr)
\]
and
\[
\cofib\bigl(E(X)\to\Log E(X\times\square^r)\bigr)
\simeq
\map_{\MS(S)}\bigl(X_+,E\otimes\ol{\Log}_{[r]}^\vee\bigr).
\]
\end{prop}
\begin{proof}
In \eqref{eq:cubical-logarithm}, duality identifies $E(\Sigma_X)$ with
$\map_{\MS(S)}\bigl(X_+,E\otimes ((\Sigma_S)_+)^\vee\bigr)$.
Since $X_+$ is compact, we can take the colimits inside the mapping spectrum. The cofiber formula follows by exactness.
\end{proof}

\begin{prop}
\label{prop:logarithm-motive-npi}
For $n\geq 2$ and $r\geq 0$, the endomorphism
\[
n_\pi\colon \ol{\Log}_{[r]}^\vee\longrightarrow\ol{\Log}_{[r]}^\vee
\]
is invertible.
\end{prop}
\begin{proof}
Put $Q_n:=\cofib(n_\pi\colon 1\to 1)$. Consider the induced morphism of fiber sequences
\[
\begin{tikzcd}[column sep=large]
1 \ar[r,"n_\pi"] \ar[d,"n_\pi"'] &
1 \ar[r,"i"] \ar[d,"n_\pi"'] &
Q_n \ar[r,"\partial"] \ar[d,"g"'] &
\Sigma 1 \ar[d,"n_\pi"] \\
1 \ar[r,"n_\pi"] &
1 \ar[r,"i"] &
Q_n \ar[r,"\partial"] &
\Sigma 1,
\end{tikzcd}
\]
where $g:=n_\pi$. Since
$\partial g\simeq n_\pi\partial\simeq 0$, there is a morphism $h\colon Q_n\to 1$ such that $g\simeq ih$. Then
\[
g^2\simeq gih\simeq in_\pi h\simeq 0.
\]
Thus $n_\pi$ acts nilpotently on $Q_n$.

Proposition~\ref{a.2} and repeated applications of Proposition~\ref{prop:logarithm-cubical-invariance} give
\[
Q_n^{(q)}(X)\xrightarrow{\simeq}\Log Q_n^{(q)}(X\times\square^r)
\]
for every $X\in\Sm_S$, $r\geq 0$, and $q\in\Z$.
Hence $\ol{\Log}_{[r]}^\vee\otimes Q_n\simeq 0$, which proves the claim.
\end{proof}

\section{Interacting with the Hopf map}
\label{6}

Put $T:=\P^1/1$. We review the non-$\A^1$-invariant Hopf map of \cite[\S\,2]{Hoy}
\[
\eta\colon\Sigma^{-1}T\to 1.
\]
Consider the induced fiber sequence
\begin{equation}
\label{eq:hopf-fiber}
\G_m/1
\longrightarrow
\A^1/1\oplus(\P^1-0)/1
\longrightarrow
T.
\end{equation}
By \cite[Corollary~4.11]{AHI25}, the second morphism is canonically nullhomotopic. Thus
\begin{equation}
\label{eq:hopf-splitting}
\G_m/1\simeq
\A^1/1\oplus(\P^1-0)/1\oplus\Sigma^{-1}T.
\end{equation}
Under this decomposition, the boundary $\partial\colon\Sigma^{-1}T\to\G_m/1$ is the inclusion of the third summand. Let $r\colon\G_m/1\to\Sigma^{-1}T$ be the projection onto that summand. Then $r\partial\simeq\id$.
Let $\mu$ be the multiplication on $\G_m/1$.
Desuspending the composite
\[
\Sigma^{-1}T\otimes\Sigma^{-1}T
\xrightarrow{\partial\otimes\partial}
\G_m/1\otimes\G_m/1
\xrightarrow{\mu}
\G_m/1
\xrightarrow{r}\Sigma^{-1}T
\]
gives $\eta\colon\Sigma^{-1}T\to 1$.

For a unit $a\in \Gamma(S,\cO_S^\times)$,
Hoyois \cite[\S 3]{Hoy} defined $[a]\colon 1\to \Sigma^{-1} T$,
which is given by the composite $1\xrightarrow{a} \G_{m+}\xrightarrow{r} \Sigma^{-1} T$.

\begin{lem}
\label{lem:hopf-two}
We have $2_\pi\eta\simeq 0\colon\Sigma^{-1}T\to 1$.
\end{lem}
\begin{proof}
For $n\geq 2$, the power map $s_n\colon\P^1\to\P^1$, $z\mapsto z^n$,
preserves $\A^1$, $\P^1-0$, $\G_m$, and the base point $1$.
It therefore gives a morphism of fiber sequences in \eqref{eq:hopf-fiber}
\[
\begin{tikzcd}
\G_m/1 \ar[r] \ar[d,"s_n"'] &
\A^1/1\oplus(\P^1-0)/1 \ar[r] \ar[d,"s_n"'] &
T \ar[d,"n_\pi"] \ar[r,"\partial"]&
\Sigma\G_m/1\ar[d,"s_n"]\\
\G_m/1 \ar[r] &
\A^1/1\oplus(\P^1-0)/1 \ar[r] &
T\ar[r,"\partial"]& \Sigma \G_m/1.
\end{tikzcd}
\]
Naturality of the boundary gives $\partial n_\pi\simeq s_n\partial$, hence
\begin{equation}
\label{eq:hopf-power}
n_\pi\simeq r\partial n_\pi\simeq rs_n\partial
\end{equation}
as endomorphisms of $\Sigma^{-1}T$.

Let $t$ be the coordinate on $\G_m$ and $f\colon\G_m\to S$ the structure morphism.
In $\MS(\G_m)$, we have the morphism $[t^n]\colon 1\to \Sigma^{-1}T$.
Under the adjunction $f_\sharp\dashv f^*$, $[t^n]$ corresponds to the composite
\[
f_\sharp 1\simeq\G_{m+}
\xrightarrow{s_n}\G_{m+}
\longrightarrow\G_m/1
\xrightarrow{r}\Sigma^{-1}T.
\]
Under the splitting $\G_{m+}\simeq1\oplus\G_m/1$, this is the map $(0,rs_n)$.

By \cite[Lemma~3.2 and Proposition~5.2]{Hoy},
$\eta[t^2]=\langle t^2\rangle-1=0$ in $\MS(\G_m)$.
Taking the adjoint under $f_\sharp\dashv f^*$ and restricting to the reduced summand gives
$\eta rs_2\simeq 0$. It follows from \eqref{eq:hopf-power} that $2_\pi\eta\simeq\eta 2_\pi\simeq\eta rs_2\partial\simeq 0$.
\end{proof}

\begin{lem}
\label{lem:hopf-power-difference}
For $n\geq 2$, there exists a map $b_n\colon 1\to\Sigma^{-1}T$ such that
$n_\pi-n\simeq\eta b_n$.
\end{lem}
\begin{proof}
Hoyois \cite[Theorem 3.4(i)]{Hoy} proved the identity
\[
[ab]=[a]+[b]+(\eta\otimes\id)\circ([a]\otimes[b])
\]
for units $a$ and $b$. The last term is the composite of
$[a]\otimes[b]\colon 1\to\Sigma^{-1}T\otimes\Sigma^{-1}T$ with
$\eta\otimes\id\colon\Sigma^{-1}T\otimes\Sigma^{-1}T\to\Sigma^{-1}T$.

Let $t$ and $f$ be as in the proof of Lemma~\ref{lem:hopf-two}. Applying the identity to $t^j$ and $t$ and summing over $1\leq j<n$ gives
\[
[t^n]-n[t]
=(f^*\eta\otimes\id)\circ
\sum_{j=1}^{n-1}([t^j]\otimes[t]).
\]
Under the adjunction $f_\sharp\dashv f^*$, restrict this identity to the reduced summand $\G_m/1$ of $f_\sharp 1$ and precompose with $\partial$. By the description of the adjoint of $[t^n]$, we obtain
\[
r(s_n-n)\partial
\simeq(\eta\otimes\id)b_n'\colon\Sigma^{-1}T\longrightarrow\Sigma^{-1}T,
\]
where $b_n'\colon\Sigma^{-1}T\to\Sigma^{-1}T\otimes\Sigma^{-1}T$ is obtained from the adjoint of $\sum_{j=1}^{n-1}([t^j]\otimes[t])$ by the same restriction and precomposition. By \eqref{eq:hopf-power} and $r\partial\simeq\id$, this gives
\[
n_\pi-n \simeq(\eta\otimes\id)b_n'.
\]
Tensoring on the right with $(\Sigma^{-1}T)^{-1}$ gives $n_\pi-n\simeq\eta b_n$, with $b_n$ the desuspension of $b_n'$.
\end{proof}

\begin{prop}
\label{prop:reduced-logarithm-vanishes}
For $r\geq 0$, we have $\ol{\Log}_{[r]}^\vee\simeq 0$ in $\MS(S)$.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:logarithm-motive-npi}, $n_\pi$ acts invertibly on $\ol{\Log}_{[r]}^\vee$ for every $n\geq 2$. Since $2_\pi\eta\simeq 0$ by Lemma~\ref{lem:hopf-two}, the map
\[
\eta\colon
\ol{\Log}_{[r]}^\vee\otimes\Sigma^{-1}T\longrightarrow\ol{\Log}_{[r]}^\vee
\]
is nullhomotopic. Lemma~\ref{lem:hopf-power-difference} then gives $n_\pi\simeq n$ on $\ol{\Log}_{[r]}^\vee$. Hence all positive integers act invertibly on $\ol{\Log}_{[r]}^\vee$, so $\ol{\Log}_{[r]}^\vee\otimes 1_\Q\simeq\ol{\Log}_{[r]}^\vee$, where $1_\Q$ is the rationalization of the unit.

It suffices to show that $2_\pi^j-1$ is invertible on $1_\Q$ for every $j\geq 1$. Indeed, this lets us apply Proposition~\ref{a.2} to every twist $1_\Q(q)$. Iterating Proposition~\ref{prop:logarithm-cubical-invariance} then gives
\[
1_\Q^{(q)}(X)\xrightarrow{\simeq}\Log 1_\Q^{(q)}(X\times\square^r)
\]
for all $X\in\Sm_S$, $q\in\Z$, and $r\geq 0$.
Proposition~\ref{prop:logarithm-motive} implies $\ol{\Log}_{[r]}^\vee\otimes 1_\Q\simeq 0$.

By Lemmas~\ref{lem:hopf-two} and~\ref{lem:hopf-power-difference}, we have
\[
2_\pi(2_\pi-2)\simeq 2_\pi\eta b_2\simeq 0.
\]
Thus $(2_\pi^j)^2\simeq 2^j 2_\pi^j$,
so on $1_\Q$ we have
\[
(2_\pi^j-1)\left(\frac{2_\pi^j}{2^j-1}-1\right)\simeq 1.
\]
Hence $2_\pi^j-1$ is invertible on $1_\Q$, as required.
\end{proof}

\section{Comparison}
\label{sec:comparison}

Let $(S_i)_{i\in I}$ be a cofiltered inverse system of qcqs schemes with affine transition morphisms and set $S=\lim_{i\in I}S_i$. By \cite[Propositions~3.1.4 and~3.1.6]{logSH}, base change induces an equivalence
\[
\colim_{i\in I^\op}\SmlSm_{S_i}\simeq\SmlSm_S.
\]
Taking presheaves and imposing strict Nisnevich descent and $(\P^n,\P^{n-1})$-invariance for all $n\geq 1$ gives
\[
\Sh_{\sNis}(\SmlSm_S,\Sp)[(\P^\bullet,\P^{\bullet-1})^{-1}]
\simeq
\lim_{i\in I}\Sh_{\sNis}(\SmlSm_{S_i},\Sp)[(\P^\bullet,\P^{\bullet-1})^{-1}].
\]
The transition functors in the limit are given by restriction along base change. Stabilizing with respect to $\P^1$ gives
\[
\logSH(S)\simeq\lim_{i\in I}\logSH(S_i).
\]
A similar argument yields
\(
\MS(S)\simeq\lim_{i\in I}\MS(S_i).
\)

The functor $\Sm_S\to\SmlSm_S$; $X\mapsto X$
induces a symmetric monoidal functor
\[
\omega^\sharp\colon \MS(S)\longrightarrow\logSH(S),
\]
denoted by $\lambda_\sharp$ in \cite[Construction~4.0.19]{logSH}.
Write $\omega_\sharp$ for its right adjoint.

\begin{thm}
\label{thm:motivic-log-comparison}
Let $S$ be a qcqs scheme. Then $\omega^\sharp\colon\MS(S)\to\logSH(S)$ is a symmetric monoidal equivalence.
\end{thm}
\begin{proof}
By Zariski descent and continuity, we reduce to the case where $S$ is a separated finite-dimensional noetherian scheme. 

Let $E\in\MS(S)$. Propositions~\ref{prop:logarithm-motive} and~\ref{prop:reduced-logarithm-vanishes}, applied to each twist $E(q)$, show that $E$ is logarithmic. By \cite[Proposition~5.28, Theorem~8.8, Corollary~8.9]{logSHF1}, we have $\Log E\in\logSH(S)$, and the unit $E\to\omega_\sharp\omega^\sharp E$ is identified with $E\to\omega_\sharp\Log E$. This map is an equivalence by logarithmicity, so $\omega^\sharp$ is fully faithful.

For essential surjectivity, it suffices to show that the $X_+$ with $X\in\Sm_S$ generate $Y_+$ for every $Y\in\SmlSm_S$ under colimits and desuspensions. We can work Zariski locally on $Y$. Repeated applications of the Gysin sequence \cite[Theorem~7.5.4]{logDM} and induction on $\dim Y$ conclude the proof.
\end{proof}

\appendix
\section{Cubical Suslin construction}
\label{app:cubical-suslin}

Let $\Cube$ denote the cube category. Its objects are symbols $\ul{1}^n$ for $n\in\N$. Its morphisms are generated by
\[
\begin{aligned}
\delta_{i,\varepsilon}&\colon \ul{1}^n\to \ul{1}^{n+1}
&&\text{for } 1\leq i\leq n+1 \text{ and } \varepsilon=0,1,\\
p_i&\colon \ul{1}^n\to \ul{1}^{n-1}
&&\text{for } 1\leq i\leq n,
\end{aligned}
\]
with the cubical identities.

\begin{lem}
\label{lem:cubical-endpoints}
Let $Q\colon\Cube^\op\to\cD$ be a cubical object in an $\infty$-category $\cD$ with colimits.
Then the two maps
\[
\delta_0^*,\delta_1^*\colon
\colim_{\ul{1}^m\in\Cube^\op} Q(\ul{1}^{m+1})
\rightrightarrows
\colim_{\ul{1}^m\in\Cube^\op} Q(\ul{1}^m)
\]
are homotopic, where for $\varepsilon=0,1$ the map $\delta_\varepsilon^*$ is induced by
$\delta_{m+1,\varepsilon}\colon \ul{1}^m\to\ul{1}^{m+1};\ z\mapsto(z,\varepsilon)$.
\end{lem}
\begin{proof}
For every $m$, consider the canonical morphism
\[
q_m\colon Q(\ul{1}^m)\to
\colim_{\ul{1}^i\in\Cube^\op} Q(\ul{1}^i).
\]
By the definition of colimits, for every morphism $f\colon\ul{1}^m\to\ul{1}^n$ we have
\[
q_m f^*\simeq q_n\colon Q(\ul{1}^n)\to
\colim_{\ul{1}^i\in\Cube^\op} Q(\ul{1}^i).
\]
In particular,
\[
q_m\delta_{m+1,0}^*\simeq q_{m+1}\simeq q_m\delta_{m+1,1}^*
\colon Q(\ul{1}^{m+1})\to
\colim_{\ul{1}^i\in\Cube^\op} Q(\ul{1}^i).
\]
Taking colimits on the left-hand side yields the desired homotopy.
\end{proof}

Let $\cC$ be an $\infty$-category with finite products, and let $I$ be an interval object of $\cC$ in the sense that it is equipped with morphisms
\[
i_0,i_1\colon *\rightrightarrows I,
\qquad
\mu\colon I\times I\to I
\]
satisfying
\[
\mu (\id\times i_0)\simeq i_0  p,
\qquad
\mu (\id\times i_1)\simeq \id,
\]
where $p\colon I\to *$ is the terminal morphism.
Let $\cD$ be an $\infty$-category with colimits.
For a presheaf $F$ on $\cC$ with values in $\cD$,
we define
\[
\CSing^I F(X):=\colim_{\ul{1}^n\in\Cube^\op} F(X\times I^n).
\]

\begin{lem}
\label{lem:cubical-suslin-local}
Let $F$ be a presheaf on $\cC$ with values in $\cD$.
Then $\CSing^I F$ is $I$-local.
\end{lem}
\begin{proof}
Let $X\in\cC$. Then the commutative diagram
\[
\begin{tikzcd}[column sep=large]
\CSing^I F(X\times I)
  \ar[r, "\mu^*"]
  \ar[rr, bend left=15, "p^* i_0^*"]
  \ar[rr, bend right=15, "\id"']
&
\CSing^I F(X\times I\times I)
  \ar[r, shift left, "\delta_0^*"]
  \ar[r, shift right, "\delta_1^*"']
&
\CSing^I F(X\times I)
\end{tikzcd}
\]

yields $p^*i_0^*\simeq \id$, where we use $\delta_0^*\simeq\delta_1^*$ obtained by Lemma~\ref{lem:cubical-endpoints}.
Since $i_0^*  p^*\simeq (p  i_0)^*\simeq \id$, we conclude.
\end{proof}

Set $\PSh(\cC,\cD):=\Fun(\cC^\op,\cD)$.
Let
\(
L_I\colon\PSh(\cC,\cD)\to\PSh(\cC,\cD)[I^{-1}]
\)
denote the $I$-localization functor.

\begin{prop}
\label{prop:cubical-suslin-localization}
We have $L_I\simeq \CSing^I\colon \PSh(\cC,\cD)\to \PSh(\cC,\cD)[I^{-1}]$.
\end{prop}
\begin{proof}
It suffices to show that $L_I F\to L_I\CSing^I F$ is an equivalence for every $F\in\PSh(\cC)$, since $L_I\CSing^I F\simeq \CSing^I F$ by Lemma~\ref{lem:cubical-suslin-local}.
For this, it suffices to show that
\[
F\to \ul{\Hom}(I,F)
\]
is an equivalence after applying $L_I$.
Argue as in \cite[Lemma~3.7 in \S\,2]{MV} to conclude.
\end{proof}

\bibliography{bib}\bibliographystyle{siam}

\end{document}